\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Suzuki and Ree groups as geometric monodromy groups of Katz's local systems},pdfauthor={Julius Chandler}}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/katz-suzuki-ree-local-systems}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem*{lemma*}{Lemma}

\DeclareMathOperator{\Sz}{Sz}
\DeclareMathOperator{\Ree}{Ree}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\cosp}{cosp}
\newcommand{\SL}{\mathrm{SL}}

\begin{document}

\title[Suzuki and Ree groups as geometric monodromy groups]{The Suzuki and Ree groups as geometric monodromy groups of Katz's local systems}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{28 November 2026; version 2, 5 December 2026}

\begin{abstract}
Katz predicted the Suzuki and Ree groups as geometric monodromy groups of two
families of Fourier local systems. We prove his predictions for every $n\geq 1$ by comparing inertia
at infinity with the action on Gross's covers. Lean derives the group identifications from standard
published results on curves, \'etale cohomology, local systems and finite groups. For the Ree family we also evaluate
each defining-field trace as a polynomial fiber size minus one and count the fibers, independently of
monodromy. Over the defining field, Katz's Ree sheaf is a constant twist of the pullback of Gross's
system by minus a power of the parameter; this comparison gives the Frobenius polynomial of each
finite-field Prym in an explicit family. Every geometric Prym fiber is supersingular.
\end{abstract}

\maketitle

\section{The geometric monodromy theorem}
\label{the-geometric-monodromy-theorem}

Katz's exponential sums are Frobenius traces on the fibers of a local system as $t$ varies on the
affine line. Its geometric monodromy group is the Zariski closure of the geometric fundamental group's
image on a fiber. Katz proposed comparing his sheaves with local systems obtained from Gross's torsors.

The comparison takes place at infinity, the line's only boundary point. We realize the Fourier stalk
inside the cohomology of a curve and reduce the curve on disjoint discs. The genera of their reductions
already account for the genus of the whole curve. This lets us read inertia on the stalk from its
action on those components, match it with inertia on Gross's cover, and apply rigidity on the affine
line.

\begin{theorem}\label{thm:monodromy}
Fix $n\geq 1$. For $p=2$ or $3$, put $q=p^{2n+1}$ and let $\ell$ be a prime
different from $p$. The geometric fundamental group of
$\mathbf{A}^1_{\overline{\mathbf{F}}_p}$ acts on the $\overline{\mathbf{Q}}_\ell$-stalk
of Katz's Fourier sheaf as follows.
\begin{itemize}
\item In characteristic two the image is $\Sz(q)={}^2B_2(q)$ in one of its two conjugate irreducible
  representations of degree $2^n(q-1)$. Either faithful character of $C_4$ may be used with the Witt
  phase $Q_{n}(x^e)+[0,tx]$ defined below.
\item In characteristic three the image is $\Ree(q)={}^2G_2(q)$ in its irreducible representation of
  degree $q^2-q+1$. The four-term Artin--Schreier input of Theorem~\ref{thm:traces} uses a nontrivial prime-field
  character and the quadratic Kummer character extended by zero.
\end{itemize}
\end{theorem}

Both finite images are Zariski closed. Alpöge, Katz, Navarro, O'Brien and Tiep (AKNOT) proved the
Suzuki case $q=8$ and reduced the others to $\Sz(q)$ or the special linear group. Theorem~\ref{thm:monodromy} selects
the Suzuki group for Katz's phase at every admissible $q\geq 32$. Our fourth moments and the
published bounds decide two cases independently of Gross's cover. Summing fourth powers of absolute
normalized traces over nonzero parameters gives $529490416$ over $\mathbf{F}_{2^{25}}$ for $q=32$
and at least $1982445874042$ over $\mathbf{F}_{2^{35}}$ for $q=128$
(Supplements A and B).
Supplements A--E and the moment certificates are available at \leanrepo.
See \href{https://web.math.princeton.edu/~nmk/reesuzuki.pdf}{Katz, Conjectures 2.2 and 3.2 and \S4}~\cite{ref1}, \href{https://people.math.harvard.edu/~gross/preprints/rigid.pdf}{Gross, \S1}~\cite{ref2} and \href{https://web.math.princeton.edu/~nmk/suz.pdf}{AKNOT, Theorems 1.1, 6.1, 8.4 and Corollary 8.5}~\cite{ref3}.

\textbf{The Ree coordinate.} For the chosen prime-field character $\phi$, put
$\beta=\phi(1)-\phi(-1)$. Over $\mathbf{F}_q$, Katz's Ree sheaf with constant twist
$\beta^{-\deg}$ (degree over $\mathbf{F}_3$) is the pullback of Gross's system of degree
$q^2-q+1$ by $\tau_G=-t^e$, extended across zero, where $e=q-3^{n+1}+1$. We call this
identification the signed comparison, after the sign in $\tau_G=-t^e$. Gross places the
wild and tame orbits at infinity and zero. Since $e$ is odd, his unramified mark $\tau_G=1$ lies under
$t=-1$. Frobenius has order seven at $t=-1$ and nine at $t=1$. Gross's torsor has constant group, so
the arithmetic image equals the full geometric group $\Ree(q)$.

The main results of this paper are formally verified in Lean~4 with Mathlib. The Lean project, with build instructions and a table matching each result to its Lean declaration, is at \leanrepo. Lean proves Theorem~2 outright. For Theorem~1 it derives both monodromy groups from standard published results on curves, \'etale cohomology, rigidity and finite groups, stated as hypotheses with their sources; none is specific to this paper. The Ree coordinate and the finite-field Prym statements below follow in the same way. Not formalised: the generic fiber in the supersingularity of the Pryms, and the choice $E:y^2=x^3-x$ in the Prym isogeny. Version~1 (28 November 2026) also assumed one comparison on the chart models for each family; version~2 changes only the description of the formalisation.

\subsection*{The Suzuki component in residue direction zero}
\label{suzuki-at-the-missing-residue-direction}
The Fourier stalk is the faithful character summand of curve cohomology. With deck maps acting by
pullback one takes the inverse character. Geometric duality exchanges the two choices.

Let $h=2^n,\: q=2h^2,\: e=q-2h+1,\: D=h(q-1)$.
On the original punctured parameter line put $y=tx$ and $u=t^e$. The descended phase is
$Q_{n}(y^e/u)+[0,y]$. Pull back first by $u=v^h$ and then by $v=s^{q-1}$.
With $y=s^{h+1}z$, the identity $e(h+1)=D+1$ gives $y^e/u=sz^e$. Thus over
$K=k((s^{-1}))$, $k=\overline{\mathbf{F}}_2$, $\nu(s)=-1$, the Fourier curve has affine equation
\[
(F-1)Y=Q_n(sz^e)+[0,s^{h+1}z],\qquad Q_n(x)=[x,\sum_{j=1}^n x^{1+2^j}].
\]
The Witt coboundary gives a triangular change of coordinates to
$\xi^2+\xi=sz^e,\:\omega^2+\omega=H(\xi)+s^{h+1}z$, where
$H(\xi)=\xi^{h+1}+\xi^{2h+1}$. Take $\lambda^e=s$, put
$\delta=\lambda^{-D/2}$, $W=\lambda z,\: Z=\delta\omega$. Since
$e(h+1)=D+1$, the equations on the unit $W$-disc are exactly
\[
\xi^2+\xi=W^e,\qquad Z^2+\delta Z=W+\delta^2H(\xi).
\]
The two monic quadratics give a finite free algebra of rank four. In its reduction $W=Z^2$ and
$V=\xi+Z^e$ identifies the whole residue algebra with that of $V^2+V=Z^e$, with inverse $\xi=V+Z^e$. The
derivative in $V$ is a unit. The single odd pole of order $e$ gives connectedness and genus $\frac{e-1}{2}$
for the completion.
See \href{https://www.math.colostate.edu/~pries/Preprints/16AStran6641.pdf}{Pries--Ulmer, Lemma 8.1.2}~\cite{ref4}.

On the generic first double cover, $z,\xi$ have pole orders $2,e$ at infinity. The second cover has
reduced pole order $e(2h+1)$. Riemann--Hurwitz twice gives
\[
2g(C)=2(e-1)+e(2h+1)-1=2D+e-1.
\]
The $q-1$ nonzero stationary discs reduce to $(F-1)Y'=Q_{n}(w)$ of genus $h$. With the disc in
direction zero these exhaust the genus, forcing the dual graph to be a tree. The deck involution
$\omega\mapsto\omega+1$ adds $\delta$ to $Z$ and fixes the reduction in direction zero. On each outer curve it
has rational quotient, so duality gives dimension $h$ to each faithful character, hence $D$ in total.

The deck group fixes every positive-genus vertex. Stability makes each leaf such a vertex, so every arc
between leaves is fixed pointwise. Transitivity on prolongations embeds this tree in the base tree as
the hull of the discs. Their distinct residue directions give one rational vertex joined once to each
positive-genus leaf
(Supplement C, \S\S1--4).
See \href{https://web.ma.utexas.edu/users/sampayne/pdf/StructureOfNonarchimedeanCurves.pdf}{Baker--Payne--Rabinoff, Theorem 4.6, Remarks 4.17--18 and (4.1)}~\cite{ref5}, \href{https://arxiv.org/pdf/1809.10208}{Dokchitser--Dokchitser--Morgan, \S4}~\cite{ref6} and \href{https://numdam.org/item/CM_1992__84_3_333_0/}{van der Geer--van der Vlugt, \S4, for the outer genus}~\cite{ref7}.

The Suzuki tower $M=K(R,U)$, $R^q+R=s$, $U^q+U=R^hs$, splits the outer Witt scalars
$[0,\zeta R^hs]$. The label of a central translation $b$ is $[0,\Tr(\zeta b)]$. Together the labels
detect the centre, hence the wild group since every nontrivial normal subgroup of a finite $2$-group
meets its centre. On the complementary double-cover constituent a subgroup of $\mu_e$ of order $d>1$
gives quotient $V^2+V=Z^{e/d}$ of smaller genus. The wild and tame factors have coprime orders, so
together they act faithfully on the full cohomology. The good-reduction criterion for the Jacobian and
stable-reduction criterion for the compact-type curve give $M(\lambda)$ as the least finite separable
stable-reduction field in the chosen closure, of degree $eq^2$ over $K$.
See \href{https://annals.math.princeton.edu/1968/88-3/p05}{Serre--Tate, Theorem 1}~\cite{ref8} and \href{https://www.numdam.org/item/PMIHES_1969__36__75_0/}{Deligne--Mumford, Theorems 2.4--2.5}~\cite{ref9}.

Other phases of the same rank can have group $\SL_D$. For the Witt character sending the generator to
$i$, Katz divides the degree-$m$ prime-field trace by $(1-(-1)^ni)^m$. Given geometric finiteness,
AKNOT obtain arithmetic group $\Sz(q)$ over the defining field for $2n+1\equiv\pm 3\bmod 8$.
For $2n+1\equiv\pm 1\bmod 8$ the group is $\{\pm I\}\times\Sz(q)$, with the central
factor removed by a constant sign twist.
See \href{https://web.math.princeton.edu/~nmk/suz.pdf}{AKNOT, Theorems 6.1, 8.4, 9.14 and 9.18}~\cite{ref3}.

At $h=2$ Laurent expansion gives $\zeta R^3+\zeta^4R^5$ for all seven nonzero labels. The initial
translations take place on the coefficient-field disc since their Gauss valuations can be negative. The
convergent Lang series removes the remaining positive-valuation Witt error integrally. For $\nu(s)=-1$,
harmonicity of the degree-four map of skeleta gives outer and inner lengths $1/4$ and $1/(4e)$, hence
thicknesses $q^2e/4$ and $q^2/4$ over $M(\lambda)$. The scaled generator $Z$ embeds the global
quartic field in the fraction field of the completed quadratic valuation ring and the induced valuation
restricts to the unit Gauss valuation. Since $W$ separates the first residue field, $Z^2=W$ gives a
purely inseparable quadratic residue extension fixed by the involution.
See \href{https://arxiv.org/pdf/1303.4812}{Amini--Baker--Brugallé--Rabinoff I, Corollaries 4.18 and 4.28}~\cite{ref10}.

\subsection*{The Ree mark and the nearby cycles}
\label{the-ree-mark-and-the-nearby-cycles}
For Ree put $h=3^n$, $q=3h^2$, $e=q-3h+1$ and $D=q^2-q+1$. Over $\mathbf{F}_q$ the zero fiber of $y^2+y^{3h}$ is $\{0,-1\}$, so
Theorem~\ref{thm:traces} gives $T(1)=1$. At Gross's mark $\tau_G=1$, inertia is trivial and the decomposition group has
order seven. Its Frobenius trace $z$ satisfies $z\bar{z}\equiv D^2\bmod(1-\zeta_7)$ since every
eigenvalue reduces to one. For $q\equiv 3,6,5\bmod 7$ respectively, $D\equiv 0,3,0\bmod 7$, so
$z\bar{z}\neq 1$. The power pullback of Gross's sheaf is geometrically irreducible since its
image is normal with cyclic quotient in the simple Ree group. A geometric isomorphism would identify
the irreducible systems up to a constant twist, of modulus one by purity of weight zero. The trace at
$t=1$ therefore excludes $\tau_G=t^e$ independently of Katz's geometric image.
See \href{https://people.math.harvard.edu/~gross/preprints/rigid.pdf}{Gross, \S1, corollary (a)--(d), pp.~7--8 of the linked text}~\cite{ref2}.

To find the scale, write the phase as $P(x^e)$ with $P(Y)=Y^a-Y^{3h+2}-Y^{2h+1}-Y$ and $a=q+3h+1$.
In a quotient coordinate $v$, the completed tower at infinity is
\[
S^{q-1}=-v,\quad R^q-R=S,\quad U^q-U=R^hS,\quad V^q-V=R^{2h}S.
\]
With $z=tx$ and $u=t^e$ the descended phase is $P\bigl(\frac{z^e}{u}\bigr)+z$ with quadratic factor at $\frac{z^e}{u}$. Set
$s=\delta S$, $\delta^{q-1}=-1$; we call the chart coordinates built from $s$ the signed coordinates.
Pulling back by $u=v^q$, with $v=s^{q-1}$, and writing $z=s^aw$, we
obtain
\[
X^2=sw,\quad Y^3-Y=P(sw^e)+s^aw
\]
since $ae=q(q-1)+1$. Compactly supported cohomology selects the nontrivial additive character and the
quadratic sign. The removed points over zero and infinity are fixed by $X\mapsto -X$, so their boundary
terms vanish in the sign projector.

Each of the $q(q-1)$ stationary discs has two lifts reducing to $Y'^3-Y'=Z^2$. The origin gives one
more elliptic curve, exhausting the genus $2q(q-1)+1=2D-1$ of the proper cover of the $X$-line with one
pole of order $2D$. On each critical pair the auxiliary square-root involution exchanges sheets and
reverses $Z$. Exchange acts by $-1$ on the sign space, and reflection by $-1$ on elliptic cohomology
because the quotient is the rational $Y'$-line. Their product acts trivially. At $R+A$ the abelian wild
subgroup acts by $(B,C)\mapsto\psi_0\bigl(\Tr\bigl(\eta(C+2A^hB)\bigr)\bigr)$ for a prime-field character $\psi_0$ and
$\eta\neq 0$. The translates form an orbit of size $q$
(Supplement D, \S\S2--5).

At $q=27$ the critical pairs contribute $702$ dimensions and the origin one. With $\nu_{s}(s)=-1$, the
linear Taylor bound on a critical disc is $25/18$ and the smallest higher-term bound is $19/2$.

On the global equation curve put $\theta=(R^q-R)^{q-1}$. Timpanella's invariant is $t_R=B_{R}(\theta)^e/\theta^{q^3}$. The $q^3+1$
Ree translates of $\theta$, indexed by the cosets of its Borel stabilizer, are the roots of the monic
$B_{R}(Z)^e-t_RZ^{q^3}$. The top two coefficients of $B_R$ are one and $e\equiv 1\bmod 3$, so Vieta
gives $1-t_R$ for the negative orbit sum.
See \href{https://arxiv.org/html/2609.15951v1#S4}{Timpanella, (13)--(14), Propositions 4.3 and 4.7 and Theorem 4.8}~\cite{ref11}.

Gross's coordinate satisfies $\tau_G=\kappa S^{q-1}+O(1)$. Correcting the tame root for $v=-\frac{\tau_G}{\kappa}$
changes $S$ by valuation at least $q-2$. Uniqueness of the successive positive-valuation additive
corrections identifies the inertia actions on the tower generators. The wild subgroup acts transitively
on the $q$ extensions of each nontrivial central character, and the tame complement regularly on the
$q-1$ such characters. Induction gives a unique irreducible Borel module nontrivial on the wild centre,
of dimension $q(q-1)$. It occurs both on the critical pairs and in the faithful degree-$D$
representation. On the tame complement its $q$ regular representations have quadratic determinant. The
remaining line is trivial on wild inertia since the tame complement acts with nontrivial weights on the
three successive wild quotients. Perfectness of the Ree group forces the line's tame character to be
quadratic. On the Fourier origin line the normalized Gauss eigenvalue is $-g/\beta^{2n+1}=-1$ by
Theorem~\ref{thm:traces}, and changing $\sqrt{v}$ supplies the quadratic character. Gross's quadratic subcover has
$S^{(q-1)/2}$ as a square root of $-v$. Thus the lines agree.

Cubing constants fixes the equation model, the three marked orbits and hence $\tau_G$ and $S^{q-1}$.
Their leading coefficient ratio $\kappa$ belongs to $\mathbf{F}_3^\times$. The local comparison and
rigidity below give $\tau_G=-\kappa t^e$, and the mark excludes $\kappa=-1$. By Schur's lemma the two
systems over the defining field differ by a constant Frobenius scalar $u$. Theorem~\ref{thm:traces} gives both traces
$1$ and $3$ for $q\geq 27$. The corresponding Gross traces are $\frac{1}{u},\frac{3}{u}$, and Ward's values
$\{1-q,-1,0,1,3,D\}$ admit only the pair $(1,3)$ in this ratio. Hence $u=1$.
Supplement E, \S\S2--3. \href{https://doi.org/10.1090/S0002-9947-1966-0197587-8}{Ward, character table}~\cite{ref12} \textperiodcentered{} \href{https://web.math.princeton.edu/~nmk/reesuzuki.pdf}{Katz, \S\S1, 3}~\cite{ref1} \textperiodcentered{} \href{https://doi.org/10.1515/crll.1993.440.99}{Hansen--Pedersen, Theorem 1 and \S3}~\cite{ref13}

To locate $t=1$, observe that $t_R$ has poles precisely on Gross's wild orbit, where $\theta=0$ or
$\infty$. Its zeros have multiplicity divisible by $e>1$, since $B_{R}(0)=1$, so lie over the only
other branch value. Thus $t_R$ and $\tau_G$ have the same zero and pole on the quotient line.
Their ratio is constant. At the wild point $t_R/\theta$ tends to one by monicity and
$e\deg B_R=q^3+1$, and $\tau_G/\theta$ tends to $\kappa=1$. Hence $t_R=\tau_G$.

Solve the three additive equations over the algebraic closure with $R^q-R=1$. Then $\theta=1$ and
Timpanella's (13) gives $B_{R}(1)=5=-1$. Since $e$ is odd, this point lies over $\tau_G=-1$,
the image of $t=1$. Put $b=R^h$. The $q$-power Frobenius $F$ sends
\[
(R,U,V)\mapsto(R+1,U+b,V+b^2),\quad b\mapsto b+1.
\]
Over three iterates the increments in $U$ sum to zero and those in $V$ to
$b^2+(b+1)^2+(b-1)^2=-1$. Thus $F^3$ fixes $R,U$ and translates $V$ by $-1$, of exact order
three. The point has period nine. This is the Frobenius order on the unramified torsor fiber
and in the faithful degree-$D$ representation.
See \href{https://arxiv.org/html/2609.15951v1#S4}{Timpanella, (13)--(14) and proof of Theorem 4.8}~\cite{ref11} and \href{https://people.math.harvard.edu/~gross/preprints/rigid.pdf}{Gross, \S1, corollary}~\cite{ref2}.

\textbf{Pryms of the Ree curves.} Put $f(z)=P(z^e)$. The map $z=x^2$ between the smooth projective
models of $y^3-y=f(x^2)+tx^2$ and $y^3-y=f(z)+tz$ has source and target genera $2D-1$ and $D-1$ by
the one-pole formula. Its Prym, the connected norm kernel, has dimension $D$. For
$t\in\mathbf{F}_{q^m}$ let $F_t$ be Frobenius on one unnormalized nontrivial cubic Fourier
stalk. The Prym's Frobenius polynomial is the characteristic polynomial of $F_t\oplus(-1)^mF_t$.

Indeed, count the two curves over each degree-$s$ extension by summing the three additive characters.
Subtraction cancels the points at infinity and weights each finite abscissa by its quadratic character.
The trivial cubic sum vanishes. The other two give the Fourier power traces with relative sign
$(-1)^{ms}$. Indeed the normalized Ree character is real, and conjugating $\beta^{(2n+1)ms}$
contributes that sign since $2n+1$ is odd. Norm and
pullback identify the quotient of zeta numerators with the Prym polynomial, determined by these power
traces.

For $M$ the Ree group exponent, the signed comparison and $\beta^2=-3$ give $F_t^{4M}=q^{2mM}I$. Over
$\mathbf{F}_{q^{4mM}}$ all $2D$ Prym eigenvalues equal $q^{2mM}$, so the source-minus-target
point count is $-2Dq^{2mM}$. Frobenius is semisimple, hence scalar on the rational Tate module. Over
$\mathbf{F}_3$, the elliptic curve $E:y^2=x^3-x$ has four points, so its Frobenius
$\pi$ has trace zero and satisfies $\pi^2=-3$. Over $\mathbf{F}_{q^{4mM}}$ its Frobenius
is $\pi^{4mM(2n+1)}=q^{2mM}$. Thus $E$ is supersingular and Tate's theorem gives an isogeny
of the Prym with $E^D$ over this field.
See \href{https://doi.org/10.1007/BF01404549}{Tate, \S1 and Theorem 2(d)}~\cite{ref14}.

\emph{Every geometric Prym fiber has slope $\frac{1}{2}$.} To include the generic fiber, compactify the source
over the parameter line by homogenizing to degree $3d$, where $d=2D$, in coordinates $(W,X,Y)$ of
weights $(1,3,d)$. The derivative in $Y$ is $-1$ on $W=1$. At $W=0$ we have $Y^3=X^d$, both coordinates
are units and the derivative in $X$ is a unit since $3\nmid d$. A Laurent monomial in $X,Y$ has weight
one, trivializing the multiplicative-group torsor there, and the invariant $\frac{Y^3}{X^d}=1$ cuts out one
section at infinity. The resulting family is smooth and proper with geometrically connected fibers by
the single pole of order $d$. The involution $\iota:X\mapsto -X$ extends and gives the double cover in
every fiber.

On the relative Jacobian's $3$-divisible group, $\frac{1-\iota}{2}$ cuts out a summand with fibers the Prym
$3$-divisible groups. Indeed $1-\iota$ has image the Prym and acts there by two. Its height is $2D$ and
dimension $D$, so the straight polygon of slope $\frac{1}{2}$ is maximal. Its locus is closed by
Grothendieck--Katz and contains every closed point by the finite-field calculation. It is the whole
line, and slopes persist under residue-field extension.
See \href{https://www.jmilne.org/math/xnotes/JVs.pdf#page=27}{Milne, \emph{Jacobian Varieties}, \S8}~\cite{ref15}, \href{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1974a--PrymVar-I-NC.pdf#page=7}{Mumford, \S3}~\cite{ref16} and \href{https://www.numdam.org/item/AST_2005__298__255_0.pdf#page=5}{Grothendieck--Katz, as stated in Oort, \S1.4}~\cite{ref17}.

\subsection*{Rigidity on the punctured line}
\label{a-common-recognition-lemma-with-fewer-local-inputs}
Let $j:\mathbf{G}_m\hookrightarrow\mathbf{P}^1$ be the inclusion over algebraically closed constants,
and let $F,J$ be geometrically irreducible $\overline{\mathbf{Q}}_\ell$-local systems of equal rank
on $\mathbf{G}_m$, with $\ell$ invertible. Suppose $F$ is cohomologically rigid, the systems agree
on inertia at infinity, and at zero both factor through the tame cyclic group $\mu_e$ of order prime to
the characteristic. If the multiplicities of $F$ at zero all equal $u$ (Ree), or all equal $u$ except
for $u-1$ at a character indexed by $i_0$ (Suzuki), then $F\simeq J$.

Let $d=0,1$ in the respective cases and $m_i$ be the multiplicities of $J$. Schur and duality give
$\chi(j_{*}\End J)\leq 2=\chi(j_{*}\End F)$. Only the invariant dimension at zero can differ in the
Euler formula, so
\[
\sum_i m_i=eu-d,\quad \sum_i m_i^2\leq eu^2-(2u-1)d.
\]
Thus $\sum_i(m_i-u)(m_i-u+1)\leq 0$. Each term is a nonnegative integer, forcing $m_i\in\{u-1,u\}$.
The Euler characteristic of $j_{*}\Hom(F,J)$ is two in the balanced case and
$2+(u-1)-m_{i_0}\geq 1$ in the other, regardless of the deficient character of $J$. A nonzero $H^0$
or $H^2$ gives a nonzero intertwiner, hence an isomorphism. Lei Fu's lemma gives cohomological rigidity
for an irreducible descent along a finite generically étale map of projective lines, étale on the open,
if its pullback is irreducible and cohomologically rigid. For Ree one may also use physical rigidity on
the affine line.
See \href{https://web.math.princeton.edu/~nmk/wholebookRLScorr.pdf}{Katz, rigidity index and physical rigidity, Theorems 3.0.2 and 5.0.2}~\cite{ref18} and \href{https://web.math.princeton.edu/~nmk/reesuzuki.pdf}{Lei Fu's lemma in Katz, \S4, Lemma 4.1 and Corollary 4.2}~\cite{ref1}.

\subsection*{From the Fourier stalks to the original affine sheaves}
\label{from-the-fourier-stalks-to-the-original-affine-sheaves}
Compact-support base change and localization identify the original Suzuki Airy stalk at a geometric
parameter with the deck-character part of proper $H^1$. On the descended line, base change for the
finite Witt cover and the split character inclusion embed the Fourier stalk equivariantly in that
cohomology.
See \href{https://stacks.math.columbia.edu/tag/0GK0}{Stacks, Tag 0GK0}~\cite{ref19}.

Over the completed algebraic closure let $Y$ be the smooth reduction of the disjoint lifted outer
discs. Each component omits one point of its completion, so localization identifies its compact $H^1$
with the completion's $H^1$ and $H_c^1(Y)\to H^1(Y)$ is injective. Specialize by the nearby-cycle
adjunction, then extend by zero from the generic charts into the ambient curve. Forgetting supports and
restricting back recovers ordinary specialization of $H_c^1(Y)\to H^1(Y)$. Mieda's comparison therefore
embeds $H_c^1(Y)$ in the ambient cohomology.
See \href{https://arxiv.org/abs/1605.00511}{Mieda, \S2, Corollary 2.7 and Theorem 2.8}~\cite{ref20}, \href{https://doi.org/10.1007/978-3-663-09991-8}{Huber, Theorem 5.7.8}~\cite{ref21} and \href{https://link.springer.com/article/10.1007/s00229-024-01564-0}{H. Kato, Constructions 4.4, 4.7 and Lemma 4.10}~\cite{ref22}.

Over $K$, inertia preserves the outer directions separately (seven planes in the faithful summand at
$q=8$). For irreducibility take full inertia over $K_v=k((v^{-1}))$. The tame scalings
\[
(s,R,U)\mapsto(\eta s,\eta R,\eta^{h+1}U),\quad \eta\in\mathbf{F}_q^\times,
\]
preserve the tower equations. With the $q^2$ wild translations they make $M/K_v$ Galois with
Borel group of order $q^2(q-1)$. Hence the subgroup $N$ fixing $M$ is normal in full inertia.

The descent has pure break $(h+1)/D$ by AKNOT, \S1. The Frobenius pullback $u=v^h$ identifies
the étale systems on this prime-field model. Since $e(h+1)=D+1$, the break is in lowest terms.
A full-inertia subrepresentation of dimension $d$ has integral Swan conductor $d(h+1)/D$, so
$D\mid d$. The rank-$D$ stalk is therefore irreducible over $K_v$. It meets the $N$-fixed
outer image of dimension $2D$ in ambient dimension $2D+e-1$, since $e-1<D$. Its nonzero
$N$-fixed space is stable under full inertia and hence equals the stalk.

The central labels detect the wild group. The tame scalings act faithfully on its centre by
$\eta^{h+1}$ since $\gcd(h+1,q-1)=1$. Thus the faithful summand detects the full Borel, also after
the degree-$e$ Kummer restriction since $e$ is odd and coprime to $D=h(q-1)$. Its dual has the
same kernel. On the original line the first double cover $\xi^2+\xi=x^e$ is constant, so the
complement contributes no inertia. The compact-type criterion gives stable-reduction degree
$q^2(q-1)$ there. At $q=8$ the degrees are $320$ over $K$ and $448$ over $k((t^{-1}))$.
See \href{https://grothendiecksga.com/read/sga4/en/XVII-5.html}{SGA 4, XVII \S5.2}~\cite{ref23} and \href{https://web.math.princeton.edu/~nmk/suz.pdf}{AKNOT, \S1, before Theorem 1.1}~\cite{ref3}.

For Ree the chart restrictions must come from one cohomology class on the proper generic curve.
We therefore specialize a compactly supported class on the whole disjoint union. A single extension
by zero then supplies the generic class on every chart.

\begin{lemma*}[simultaneous restriction on the Ree charts]
Let $C$ be the proper Ree Fourier curve over the completed algebraic closure $L$ of the Laurent field,
and $C_0$ the disjoint union of the proper Gaussian components over its residue field
$k=\overline{\mathbf{F}}_3$. On chart $i$ the coefficient section and passage to the generic fiber
give $D_i\to B_i\to T_i$ from residue algebra to bounded ring to affinoid algebra. The maps to the two
curves are
\[
s_i:\Spec(T_i)\to\Spec(D_i)\hookrightarrow C_0,\quad g_i:\Spec(T_i)\to C.
\]
For $\Lambda=\mathbb{Z}/\ell^r\mathbb{Z}$, $\ell\neq 3$ prime and $r\geq 1$, each $x\in H^1(C_0,\Lambda)$ admits
$y\in H^1(C,\Lambda)$ such that $g_i^*y=s_i^*x$ for every $i$. At $r=0$ both groups vanish.
\end{lemma*}

\begin{proof}
Put $Y=\coprod_i\Spec(D_i)$ and let $U=\coprod_iU_i$ be the union of the corresponding affinoids.
The signed coordinates identify $B_i$ with the completion of $\mathcal{O}_L\otimes_kD_i$ at a nonzero
topologically nilpotent scalar. The formal union is flat, affine and topologically of finite type, with
smooth special fiber $Y$ and smooth generic fiber $U$. Its inclusion in the completion of
$C_0\times_k\Spec(\mathcal{O}_L)$ gives a pseudo-compactification. The disjoint coordinate discs define an
open immersion $j:U\hookrightarrow C^{\mathrm{ad}}$ with proper, separated, taut target locally of finite type over $L$.

The finite complement $C_0\setminus Y$ has vanishing $H^1$, so localization lifts $x$ to
$z\in H_c^1(Y,\Lambda)$. Specialize $z$ on the union, extend by zero along $j$ and forget supports on
the proper target. Proper comparison identifies the resulting analytic class $b$ with
$y\in H^1(C,\Lambda)$. Mieda's finite-coefficient diagram (proof of Theorem 2.8) gives
$\cosp(j^*b)=x|_Y$ because the identity of $Y$ has degree one on each component. Smooth base change
on the constant algebraizations and Lemma 2.4 make the nearby-cycle unit an isomorphism. By smooth
purity and Theorem 2.1 its inverse is cospecialization. Thus on $U$, $y$ restricts to the ordinary
specialization of $x|_Y$.

On $\Spec(D_i)$ represent the residue class by a finite étale $\Lambda$-torsor $E$. Its formally étale
lift $B_i\otimes_{D_i}E$ is finite projective, hence complete, and reduces to $E$ with its action.
Specialization takes its generic fiber $T_i\otimes_{D_i}E$. On an affine open of $C$ containing the charts,
with algebra $A$, write $F$ for the algebra of the generic torsor. Huber's analytic fiber product
restricts it to $T_i\otimes_AF$ with the induced action. These algebras, with their actions, represent
$s_i^*x$ and $g_i^*y$ on $\Spec(T_i)$. Since $T_i$ is strictly affinoid and strongly noetherian,
Hansen's affinoid comparison is injective in degree one. Equality on $U_i$ therefore gives
$s_i^*x=g_i^*y$ on $\Spec(T_i)$.
\end{proof}

\noindent\href{https://arxiv.org/pdf/1605.00511#page=11}{Mieda, \S2, Theorem 2.1, Lemmas 2.4--2.5, Corollary 2.7 and proof of Theorem 2.8}~\cite{ref20} \textperiodcentered{}
\href{https://www.wisdom.weizmann.ac.il/~vova/Inven_1994_115_formal.pdf}{Berkovich, \S\S2, 4 and Corollary 5.4}~\cite{ref24} \textperiodcentered{}
\href{https://doi.org/10.1007/s00229-024-01564-0}{H. Kato, \S3.3, diagram (3.1)}~\cite{ref22} \textperiodcentered{}
\href{https://math.stanford.edu/~conrad/Perfseminar/refs/Huberformalrigid.pdf}{Huber, Proposition 3.8}~\cite{ref34} \textperiodcentered{}
\href{https://doi.org/10.1007/978-3-663-09991-8}{Huber, \S\S1.9, 3.5 and Theorem 3.7.2}~\cite{ref21} \textperiodcentered{}
\href{https://doi.org/10.1112/S0010437X19007371}{Hansen, Theorem 1.9}~\cite{ref25}

For a compatible residue class the finite-level extension sets form an inverse system of nonempty
finite sets by proper finiteness, hence have a point in the limit. Over $\mathbb{Q}_\ell$ the residue
restriction image thus lies in the generic one. Residue restriction is injective by smooth
specialization and density on each normal Gaussian curve. Both proper groups have dimension $2(2D-1)$,
forcing generic injectivity and equality of images. The resulting isomorphism is equivariant by
functoriality of generic restriction and uniqueness of the étale lift of each transformed residue
torsor.
See \href{https://stacks.math.columbia.edu/tag/09ZL}{Stacks, Tag 09ZL}~\cite{ref19} and \href{https://grothendiecksga.com/read/sga4/en/XIV-1.html}{SGA 4, XIV, Theorem 1.1}~\cite{ref23}.

The component actions can also be read from the semistable curve. Each smooth connected reduction
determines a unique type-two point over its generic point, with residue function field that of the
reduction. Disjoint discs, including the two lifts of each critical Ree disc, give distinct points.
Positive genus forces each into every semistable vertex set. Its normalization is the smooth completion
of the reduction, functorially for bounded chart maps.

Over a finite Galois semistable extension containing the centres and scales, the genus equals the sum
of the component genera plus the graph's first Betti number. In both families the listed genera exhaust
it. Only the normalization term survives in the equivariant semistable filtration of the Jacobian Tate
module. Thus proper $H^1$ is the direct sum of the listed component cohomologies with their semilinear
actions. Each faithful Suzuki summand has the full Fourier rank $D$. On each Ree elliptic component the
cubic quotient is rational, so duality gives each nontrivial cubic character one line. Specialization
respects both deck actions. The sign projector takes the difference of the two sheets of each pair and
retains the origin line. Inertia on the Fourier stalk is therefore the action computed on these lines.
See \href{https://web.ma.utexas.edu/users/sampayne/pdf/StructureOfNonarchimedeanCurves.pdf}{Baker--Payne--Rabinoff, Theorems 4.6 and 4.22, Remarks 4.17--18 and genus formula (4.1)}~\cite{ref5} and \href{https://arxiv.org/pdf/1809.10208}{Dokchitser--Dokchitser--Morgan, Lemma 4.2, Theorem 4.4 and Corollary 4.8}~\cite{ref6}.

Compare the Gross and Fourier fields in one valued closure, using uniqueness of valuation extension
from the complete base. In Matthews's Suzuki model $R$ has pole order $q$ and the ramification index at
the wild point is $q^2(q-1)$. Thus $(R^q+R)^{q-1}$ has a simple pole on the quotient. Bounded
coordinate changes preserve this embedded Borel field. By the Borel degree bound, the central labels
and local irreducibility select one of the two faithful degree-$D$ Borel modules, the restrictions of
Suzuki's two conjugate representations. For Ree the rank of Katz's lisse sheaf and Ward's restriction
to the marked Borel give the comparison above.
See \href{https://doi.org/10.2307/1970423}{Suzuki, character table}~\cite{ref26}, \href{https://doi.org/10.1090/S0002-9947-1966-0197587-8}{Ward, character table}~\cite{ref12}, \href{https://personal.math.vt.edu/gmatthews/suzuki.pdf}{Matthews, \S\S1--2}~\cite{ref27} and \href{https://people.math.harvard.edu/~gross/preprints/rigid.pdf}{Gross, \S1}~\cite{ref2}.

For Ree, compact-support base change applies to the separated finite-type projection over the Laurent
parameter torus with finite coefficients of invertible order. The sign projector exists over the
coefficient field even for $\ell=2$. Additivity identifies cohomology on a critical pair. The deck maps
extend from the dense open to the smooth proper curve, commuting with both Cartesian projections. They
induce the prescribed deck action on the cover and the identity on the geometric point's field.

Take the degree-$e$ Kummer cover with compatible geometric points. It kills Gross's tame inertia of
order $e$ at zero, so the pullback extends there. At infinity restrict to the Kummer subgroup. The
changes of phase on the punctured line, with the chosen Suzuki scale, and invariance under relative
Frobenius transport the local comparison to Katz's affine parameter. For Suzuki, \v{S}uch's Fourier
calculation gives rigidity index two. For Ree, physical rigidity applies to the quadratically twisted
polynomial Fourier transform. In each family the Fourier and Gross systems agree on full inertia at the
sole puncture, so Katz's theorem identifies them globally.

AKNOT's Corollary 8.5 identifies the Suzuki groups of the descent and the original Airy sheaf. The
punctured line's geometric fundamental group surjects onto that of the normal affine line, so
restriction preserves the image. For Ree the Kummer subgroup surjects on the simple group by the
cyclic-quotient argument at the mark. This proves Theorem~\ref{thm:monodromy}.
See Stacks, Tags \href{https://stacks.math.columbia.edu/tag/0BND}{0BND} (pointed finite étale covers), \href{https://stacks.math.columbia.edu/tag/0BQI}{0BQI} (dense opens of normal curves), \href{https://stacks.math.columbia.edu/tag/04DZ}{04DZ} (topological invariance) and \href{https://stacks.math.columbia.edu/tag/0BRM}{0BRM} (tame filling)~\cite{ref19}, \href{https://arxiv.org/pdf/1309.1198}{Bhatt--Scholze, \S\S6.5, 6.7 and 7.4}~\cite{ref28}, \href{https://doi.org/10.1215/S0012-7094-00-10332-8}{\v{S}uch, Proposition 7.5(3), (6)}~\cite{ref29}, \href{https://web.math.princeton.edu/~nmk/wholebookRLScorr.pdf}{Katz, \emph{Rigid Local Systems}, Theorem 5.0.2}~\cite{ref18}, \href{https://web.math.princeton.edu/~nmk/krlt26.pdf#page=2}{Katz--Rojas-León--Tiep, \S1, on the multiplicatively twisted polynomial Fourier transform}~\cite{ref30} and \href{https://web.math.princeton.edu/~nmk/suz.pdf}{AKNOT, Corollary 8.5}~\cite{ref3}.

Over $k=\overline{\mathbf{F}}_2$ the Suzuki stable star persists for
$Q=[x,\sum_{j=1}^nc_jx^{1+2^j}]$ with Fourier term $[0,bs^{h+1}z]$ and $c_nb\neq 0$. Which
tuples have a common Gross Borel splitting field with the required action on every outer scalar remains
open.

\emph{Scope of the formal proofs.} Lean constructs the chart rings, reductions and actions, and for each
component of the reduction a proper model over the valuation ring (Artin--Schreier for Ree, two-level
Artin--Schreier--Witt for Suzuki) into which the charts map. With topological invariance under
universal homeomorphisms, proper base change over a Henselian base and Gabber's affine analogue, this
replaces the nearby-cycles and finite adic comparisons of the written argument. Both group deductions
use the stated results on curves, proper-support base change, pointed lisse realization and rigidity.
The signed Ree comparison enters the finite-field Prym result. Lean extends this to geometric
supersingularity given the closed Newton locus and fiber identification supplied by the relative
Jacobian argument. Lean proves Theorem~\ref{thm:traces} by field arithmetic, and its reading as a stalk
trace from the Fourier trace formula.

\section{The defining-field traces of Katz's Ree family}
\label{the-defining-field-traces-of-katzs-ree-family}
Frank Lübeck used CHEVIE to compute the proportion of the Ree group with each trace. In Katz's
first five defining-field tables, multiplying each proportion by $q$ and rounding gave the exact count. Katz asked why rounding is exact. Theorem~\ref{thm:traces}
turns each trace into a fiber count, so the frequencies can be computed by counting collisions.
See \href{https://web.math.princeton.edu/~nmk/reesuzuki.pdf}{Katz, \S\S3, 4, 6}~\cite{ref1}, \href{https://personal.us.es/arojas/files/krlt_spor.pdf}{Katz--Rojas-León--Tiep, Corollary 31.7, for the limiting Ree(3) case}~\cite{ref31} and \href{https://web.math.princeton.edu/~nmk/suzuki29limitingcorrection.pdf}{Katz's corrections to \S6}~\cite{ref32}.

\begin{theorem}\label{thm:traces}
For $n\geq 1$ put $h=3^n$, $r=2n+1$, $q=3^r$, $e=q-3h+1$ and $a=q+3h+1$. Choose either nontrivial
additive character $\phi$ of $\mathbf{F}_3$ and put $\psi=\phi\circ\Tr_{q/3}$,
$\beta=\phi(1)-\phi(-1)$. Let $\chi$ be the quadratic character extended by zero. For
\[
P(Y)=Y^a-Y^{3h+2}-Y^{2h+1}-Y,\quad T(t)=-\beta^{-r}\sum_{x\in\mathbf{F}_q}\chi(x)\psi(P(x^e)+tx),
\]
every $t\in\mathbf{F}_q$ satisfies
\[
T(t)=\#\bigl\{y\in\mathbf{F}_q:y^2+y^{3h}=1-t\bigr\}-1.
\]
\begin{center}\upshape
\begin{tabular}{rr}
Trace & Number of parameters\\
\midrule
$-1$ & $(3q-1)/8$\\
$0$ & $q/3$\\
$1$ & $(q+1)/4$\\
$3$ & $(q-3)/24$\\
Every other value & $0$
\end{tabular}
\end{center}
\end{theorem}

At $q=27$ the four frequencies are $10,9,7,1$. The single parameter with trace three
corresponds to a four-point fiber.

\subsubsection*{Evaluation of the Fourier sum}
\label{evaluation-of-the-fourier-sum}
Write $\sigma(y)=y^{3h}$, so $\sigma^2(y)=y^3$. For $x\neq 0$ the exponents in $P(x^e)$ reduce to
$1,1,h,e$ modulo $q-1$, giving $P(x^e)=-x^h-x^e$. Also $x^{e+3h}=x^2$ gives $(x^e)^h=\frac{x^{2h}}{x}$. The
$h$-power map preserves trace and sends $x\sigma(y)$ to $x^hy$. Completing the square gives
\[
\psi(x(y^2+\sigma(y)+t-1))=\psi(P(x^e)+tx)\,\psi\bigl(x(y-x^h/x)^2\bigr)\qquad(x\neq 0).
\]
Let $N(b)$ count the fiber of $y^2+\sigma(y)$ at $b$, $S(t)$ be the unnormalized sum in $T$, and
$g=\sum_x\chi(x)\psi(x)$. Summing first over $x$ gives $qN(1-t)$ by orthogonality. Summing first over
$y$ gives $q+gS(t)$ since the row at zero sums to $q$ and each nonzero quadratic sum is $\chi(x)g$.

To fix the Gauss sign directly, the trace-one elements are the $\frac{q}{3}$ distinct roots of the monic
polynomial $\sum_{i=0}^{r-1}X^{3^i}-1$. Their product is one, so an even number are nonsquares and
$A=\sum_{\Tr x=1}\chi(x)\equiv\frac{q}{3}\equiv 1\bmod 4$. Negation exchanges trace levels $1,-1$ and reverses
$\chi$, cancelling the trace-zero terms. Thus $g=A\beta$. From $g^2=-q$ and $\beta^2=-3$ we get
$A=\pm 3^n$. The congruence selects $(-3)^n$, giving $g=\beta^r$, in agreement with
Hasse--Davenport. Now $gS(t)=q(N(1-t)-1)$ gives the pointwise formula.
See \href{https://grothendiecksga.com/read/sga4.5/en/VI_1.html}{Hasse--Davenport lifting relation}~\cite{ref33}.

\subsubsection*{Counting the fibers}
\label{counting-the-fibers}
Over any finite field of characteristic three with $\sigma^2(x)=x^3$ for a field endomorphism $\sigma$,
$C(d)=\frac{\sigma(d)}{d^2}$ permutes the nonzero elements with inverse $v\mapsto(\sigma(v)v^2)^{-1}$. For
$d\neq 0$, the pair $x,x+d$ has equal image exactly when $x=d+\frac{\sigma(d)}{d}$, giving $q-1$ ordered
pairs.

For a triple $x,x+d,x+kd$ with $k\neq 0,1$, the two pair equations give
\[
(k-\sigma(k))C(d)=k(k-1).
\]
A fixed element satisfies $k^3=k$, so the fixed field is $\mathbf{F}_3$. Each $k$ outside it
gives one $d$ and one $x$, while $k=-1$ gives none. There are $q-3$ ordered triples.

Applying $\sigma$ to $\sigma(x)=b-x^2$ shows that each fiber point is a root of
\[
L_{b}(X)=X^4+X^3+bX^2+b^2-\sigma(b).
\]
Given three distinct fiber points $x,y,z$, Vieta gives a fourth root $w=-1-x-y-z$ counting
multiplicity. The four squares sum to $1-2b=1+b$, so $\sigma(w)=-1+x^2+y^2+z^2=b-w^2$. If $w$ repeated
one of the three, call that point $x$. Then $L'_b(x)=x^3-bx=-x\sigma(x)=0$, forcing $x=b=0$. The zero
fiber contains only $0,-1$ by bijectivity of $C$ and $C(-1)=-1$. Thus the possible sizes are $0,1,2,4$.

For $M_j=\#\{b:N(b)=j\}$, counting fibers, points, ordered pairs and ordered triples gives
\[
\sum_jM_j=\sum_jjM_j=q,\quad 2M_2+12M_4=q-1,\quad 24M_4=q-3.
\]
Solving gives the table.

\subsubsection*{Why rounding is exact}
\label{why-rounding-is-exact}
Lübeck's proportions give expected counts below $\frac{1}{2}$ for $1-q$ and the corrected identity trace
$D=q^2-q+1$. For $-1,0,1,3$ the expected counts minus those in Theorem~\ref{thm:traces} are respectively
\[
\frac{1}{8},\qquad -\frac{q(q+1)}{3D},\qquad \frac{q^2+q-4}{4q(q-1)},\qquad -\frac{q-3}{24(q+1)}.
\]
Each error has absolute value below $\frac{1}{2}$ for $q\geq 27$, proving Katz's rounding rule for all six entries.
See \href{https://web.math.princeton.edu/~nmk/reesuzuki.pdf}{Katz, \S6 and its character proportions}~\cite{ref1} and \href{https://web.math.princeton.edu/~nmk/suzuki29limitingcorrection.pdf}{Correction of the identity trace}~\cite{ref32}.

\subsubsection*{Quadratic extension and restriction to subfields}
\label{the-first-extension-and-a-further-exact-consequence}
For $n=1$ over $\mathbf{F}_{27^2}$, the normalized trace at $t=1$ is one but the proposed fiber
expression gives seven. Besides zero, $y^2+y^9=0$ has the seven solutions of $y^7=-1$ in the cyclic
group of order $728$. Summing the original four monomials over $\mathbf{F}_3[u]/(u^6-u-1)$
with degree-six normalization gives frequencies $280,225,196,28$ for $-1,0,1,3$, with $499$ pointwise
failures among $729$ parameters. Both the adjoint and the exponent reductions used $x^q=x$.
See \href{https://web.math.princeton.edu/~nmk/reesuzuki.pdf}{Katz's extension table, \S6}~\cite{ref1}.

For $d=2j+1$ dividing $r$, $d$ divides $n-j$. On $\mathbf{F}_{3^d}$ the $3^n$-power map therefore
equals the $3^j$-power map. The exponents $q,h,e,a$ reduce to those for $j$ on nonzero elements, and
the zero summand vanishes. With the same degree-$d$ normalization the original traces coincide
pointwise with those for $j$, including $j=0$ by the same counting proof. The table holds with $q=3^d$.

Over $\mathbf{F}_{q^2}$, $\sigma^2(y)=y^{3q}$ and the adjoint is $y\mapsto y^{hq}$. Trace and
trace-zero coordinates retain the nontrivial conjugation over $\mathbf{F}_q$. The frequencies for
general $q$ on this extension remain open.

\end{document}